\documentclass[11pt]{article}

\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local support obstructions to catalytic preparation of chiral states},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\mathrm{id}}\newcommand{\cH}{\mathcal H}\newcommand{\cA}{\mathcal A}
\newcommand{\one}{\mathbf 1}\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}\newcommand{\ketbra}[1]{\ket{#1}\bra{#1}}
\newcommand{\blank}{\boldsymbol{0}}
\title{Local support obstructions to catalytic preparation of chiral states}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
Can a critical spin layer act as a reusable catalyst for preparing a chiral bulk? If the outgoing catalyst has full-rank density matrices on the circuit's light cones, exact preparation of a pure independent output induces a reversible locality-preserving action on the entire catalyst algebra. For fixed-period reference states, a uniform positive lower bound on the smallest catalyst eigenvalue in each fixed window and purity of the limiting target suffice even when the joint local error only tends to zero. An entropy estimate selects a growing window on which replacing the catalyst by the trace recovers the blank input. Removing the induced catalyst dynamics then excludes a bosonic E8 bulk by established two-dimensional phase obstructions. Distinguishable gapped sectors satisfy an exact cycle constraint, and certain stabilizer spectators admit the robust argument. A different, explicit repeated-use error floor assumes faithfulness of the target rather than of the catalyst. For finite-range Gaussian dynamics, a separate rational-projector argument rules out nonzero total Chern number for an analytic output with exactly returned catalyst covariance. The general constrained critical catalyst remains open.
\end{abstract}

\section{A critical layer as a catalyst}
Place an unentangled sheet of spins above an array of independent critical XX chains. A local circuit can entangle both sheets. Could it leave every chain just as it was and put the upper sheet in the bosonic E8 phase? This target has no nontrivial anyons, but its chiral central charge is eight \cite{lan}. If both sheets were gapped, additivity of the chiral charge would give an immediate contradiction. The lower sheet in this example is gapless. Assigning it a chiral charge just to cancel that charge from both sides would assume the missing step.

Instead consider what a local piece of the output can exclude. Every bounded block of the XX array has a density matrix of full rank, even though the entire state can be pure. A positive local operator that annihilates the output cannot use the catalyst part of that block to single out its actual state. Applied to the conjugated blank-spin constraints, this observation turns the action of the circuit on a single input vector into its action on an entire tensor factor. Exact return of one specially chosen state then yields a reversible local dynamics on all catalyst states. This dynamics can be removed without leaving a critical layer in the topological comparison.

Approximate return raises a different difficulty. The number of blank-spin constraints is extensive. Accumulating their individual errors need not yield a useful global bound. Our main thermodynamic argument instead estimates an \emph{entropy deficit per cell}. This permits an inhomogeneous circuit to have exceptional locations, but guarantees a growing region in which its inverse recovers a product blank and a tracial layer. Purity of the infinite-volume target turns that single limiting identity into two mutually inverse local channels.

Our assumptions concern strictly bounded propagation. They are stronger than evolution with decaying tails and do not follow from equality of infrared descriptions. Critical catalysts for symmetry-protected transformations are known \cite{stephen}; we do not require the circuit that eliminates the catalyst to obey a symmetry. No-go results for sequential preparation in a cylinder \cite{fan} have different input geometry. A modular commutator without further hypotheses does not certify the chirality needed here \cite{gass}. We use an established two-dimensional phase obstruction only \emph{after} eliminating the critical matter.

Sections~\ref{s:exact} and \ref{s:robust} give the finite and limiting elimination arguments. Section~\ref{s:target} puts the rank assumption on the target instead. Sections~\ref{s:sector} and \ref{s:stabilizer} treat constrained spectators. Section~\ref{s:gauss} concerns a separate band-theoretic problem. Finite controls and the scope of the conclusions appear at the end.

\section{Exact support and reversible compression}\label{s:exact}
Take square tori with bounded site density and fixed finite local dimensions. A bounded-depth, bounded-gate-diameter circuit $U$ and its inverse have a common causal radius $R$: conjugating an observable supported on $Y$ gives one supported on its $R$-neighborhood. There are system and catalyst tensor factors $S,C$ at each cell. We use the same letter for a pure state and its density matrix when the meaning is clear. Write $\blank$ for the product of the blank vectors. A quantum cellular automaton (QCA) is a $*$-automorphism of the observable algebra with bounded propagation in both directions. Its finite-volume action is unitary. A partial expectation against a sheet state, even an entangled state, does not enlarge the support on the other sheet.

\begin{theorem}[Elimination on a finite torus]\label{t:exact}
Suppose $U(\blank\otimes C)U^\dagger=E\otimes C'$ with $E=\ketbra{e}$ pure. For each blank-site projector $q_x=\one-\ketbra{0_x}$, write $h_x=U(q_x\otimes\one)U^\dagger$. Assume the reduction of $C'$ is faithful on the catalyst part of a supporting region for each $h_x$. Then there is a unitary $V$ of the catalyst such that
\[
 U(\ket{\blank}\otimes\phi)=\ket e\otimes V\phi
 \qquad(\phi\in\cH_C).
\]
Both $V$ and $V^\dagger$ propagate observables by at most $R$, and $VCV^\dagger=C'$. In particular a returned mixed state is allowed.
\end{theorem}
\begin{proof}
If $h,\rho\ge0$ and $\Tr(h\rho)=0$, then $h^{1/2}\rho^{1/2}=0$. On a support $X$ of $h_x$, the true outgoing density matrix is $E_{X_S}\otimes C'_{X_C}$. Thus $h_x$ annihilates $\supp E_{X_S}\otimes\cH_{X_C}$. The Schmidt expansion of $\ket e$ across $X_S$ places all its local vectors in that support. Consequently $h_x$ kills $\ket e\otimes\phi$ for \emph{every} global $\phi$, including those entangled across the boundary of $X_C$.

The common zero space of all $h_x$ is $U(\ket{\blank}\otimes\cH_C)$, of dimension $\dim\cH_C$. We have just exhibited a subspace $\ket e\otimes\cH_C$ of exactly that dimension. Equality gives $V$, not merely an isometric injection into a larger space. For every catalyst observable $O$,
\begin{align*}
 V^\dagger O V&=\bra{\blank}U^\dagger(\one\otimes O)U\ket{\blank},\\
 V O V^\dagger&=\bra e U(\one\otimes O)U^\dagger\ket e .
\end{align*}
The second identity uses surjectivity onto the whole output subspace. The two partial expectations have the stated supports. Applying the factorization to the given density matrix proves the last assertion.
\end{proof}

For an on-site pure product $b$ on $C$, the physical QCA $W=(\one\otimes V^\dagger)U$ sends $\blank\otimes b$ to $E\otimes b$. The support theorem itself uses no QCA classification. For a family of square tori with fixed range and bounded density and on-site dimensions, the finite-system theorem of Haah \cite[Appendix A, Theorem A.1]{haah} (see also \cite{fh}) applies directly after splitting each site into prime-dimensional factors. It gives a bounded-depth circuit up to a bounded-displacement shift, including shifts around noncontractible cycles. Pair the shift with its inverse on a second set of factors initialized to a standard product: two layers of swaps realize the paired action and return the auxiliary product. Thus stable circuit comparison on these tori does not require periodizing a plane QCA. Alternatively, $W$ conjugates independent blank projectors to commuting local projectors with a unique ground vector $\ket e\otimes\ket b$. For two nonnegative finite-torus parents with the same ground projector $P$ and gaps $\Delta_1,\Delta_2$, their convex combination is bounded below by $\min_i\Delta_i(\one-P)$. For this second argument, the target parent must have $\ket e$ as its \emph{unique} torus ground vector. After adding a product parent for $b$ and subtracting both ground energies, the common projector is then $\ketbra{e}\otimes\ketbra{b}$. A gap above a degenerate ground space merely containing $\ket e$ does not give this interpolation. The support theorem itself needs no target Hamiltonian. For a uniformly local, uniformly gapped family representing a bulk phase to which the thermal-Hall invariant applies, this path identifies the target's response with that of a commuting-projector phase, excluding E8 \cite{ks}. A single finite torus does not itself determine a bulk response. Chirality refers to a gapped \emph{bulk}, not a gapped open boundary.

Product ancillas on the catalyst can be moved into the system if their pure final values are specified. A fixed circuit change of catalyst basis only increases the faithfulness radius by a constant. The same dimension proof works when the input system state $a$ is the unique common zero of bounded local positive terms, by conjugating those terms instead of the $q_x$. Neither locality compression needs $a$ to be a product. One gets stable QCA equivalence of $a$ and $e$, not preparation of $e$ from a product unless $a$ itself permits that conclusion. No input gap is needed for this algebraic variant.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/support.pdf}
\caption{Local faithfulness. \textbf{A.} In a basis adapted to the system reduction, the support of the product reduction fills every catalyst column along each supported system direction. A positive constraint of zero expectation annihilates this entire subspace (Theorem~\ref{t:exact}). The row and column counts are schematic. \textbf{B.} For intervals of the infinite half-filled XX chain, all displayed smallest many-body eigenvalues are positive, including $1.83\times10^{-20}$ at eight sites. Points show computed intervals, not an asymptotic fit.}\label{f:support}
\end{figure}
\paragraph{Critical XX sheet.}
Take $H=-\sum_{x,y}(X_{x,y}X_{x+1,y}+Y_{x,y}Y_{x+1,y})$. On rows of periodic length $4m+2$, use the half-filled ground state, and take the product over rows. In the infinite half-filled chain, the one-particle correlation matrix $G$ on $\ell$ consecutive spins has quadratic form
\[
 v^\dagger Gv=\int_{\mathrm{occ}}\left|\sum_{j=0}^{\ell-1}v_j e^{ikj}\right|^2
 \frac{dk}{2\pi}.
\]
Here $\mathrm{occ}=(-\pi/2,\pi/2)$ modulo $2\pi$. The corresponding integral over the complementary arc gives $v^\dagger(\one-G)v$. A nonzero polynomial cannot vanish on either open arc. On a periodic row of length $L$ the integral is instead $L^{-1}$ times the sum over occupied momenta, and $\ell$ distinct occupied and $\ell$ distinct empty momenta suffice for the same strict inequalities by the root count. The many-body interval eigenvalues are products of the occupation eigenvalues and their complements \cite{peschel}. The contiguous spin interval has the same spectrum by the Jordan--Wigner correspondence in a parity eigenstate. Therefore the block is faithful. Partial traces and products across rows preserve faithfulness, and convergence of each fixed block supplies a size-independent lower eigenvalue there. The array is anisotropic critical matter, not an isotropic critical field theory in two spatial dimensions. Its full-rank statement is exact. Even an eight-spin block has smallest eigenvalue about $1.83\times10^{-20}$ in the thermodynamic limit. A rank assigned by a numerical cutoff would answer the wrong question (Figure~\ref{f:support}).

\section{A robust obstruction from an entropy density}\label{s:robust}
Block a fixed common translation period into one cell. Let the system and catalyst dimensions per cell be $d\ge2$ and $d_C$, and let $N=L^2$ count cells on the torus. Write $\tau_C=\one/d_C^N$, $T(\rho,\omega)=\tfrac12\|\rho-\omega\|_1$, and $h_2(t)=-t\log t-(1-t)\log(1-t)$, with $0\log0=0$. Use natural logarithms and put $f_d(t)=h_2(t)+t\log(d-1)$.

\begin{theorem}[Vanishing joint local error]\label{t:rob}
Let fixed-period target and remainder states $E_L,C_L'$ converge locally, with pure target limit $e$. Suppose the outgoing state $\rho_L=U_L(\blank\otimes C_L)U_L^\dagger$ differs from $E_L\otimes C_L'$ by trace distance at most $\eta_L\to0$ on every translate of a fixed window containing the conjugated blank constraints. Assume $C'_{L,W}\ge\mu\tau_W$ on every catalyst part $W$ of these windows with $\mu>0$ independent of $L$ and location. Dimensions, depth, and gate diameters are uniformly bounded; let $R$ be a common propagation radius of the circuits and their inverses. Then there is a physical QCA on the plane which takes $\blank\otimes b$ to $e\otimes b$ for every catalyst product state $b$. Its propagation is at most $2R$ under the radius convention above. No periodicity of the circuits is required.
\end{theorem}

The input remainder $C_L$ need not equal $C_L'$. Local convergence of the reference remainder is a convenient family assumption; only its uniform faithfulness is used in the comparison. In the catalytic application they are the same. The hypothesis involves \emph{joint} reduced density matrices rather than independent control of their marginals. A global trace-distance bound implies this local criterion. At fixed family and resource bounds it follows that the infimum of the allowed joint errors has strictly positive lower limit for a pure E8 bulk: otherwise a violating sequence would satisfy the theorem. This conclusion is not an estimate of a universal positive constant.

\begin{proof}
We first replace the output catalyst by the trace, as a mathematical comparison only. Set
\[
 \sigma_L=U_L^\dagger(E_L\otimes\tau_C)U_L,\qquad
 p_x=\Tr(q_x\sigma_L),\qquad p=\eta_L/\mu .
\]
The expectation of $h_x$ in $\rho_L$ is zero. Its expectation in the local ideal output is at most $\eta_L$ since $0\le h_x\le\one$. Domination by $\mu^{-1}C_{L,W}'$ then gives $p_x\le p$. Pinching each system cell into its blank state and its complement increases entropy. Conditional on the latter outcome, entropy is at most $\log(d-1)$. Hence $S(\sigma_{L,S})\le N f_d(p)$ once $p\le1-1/d$, the interval of monotonicity. Unitary invariance of entropy and subadditivity yield
\begin{align}
 S(\sigma_L)&=S(E_L)+N\log d_C,\nonumber\\
 D(\sigma_{L,C}\Vert\tau_C)&=N\log d_C-S(\sigma_{L,C})
 \le S(\sigma_{L,S})-S(E_L)\le N f_d(p).\label{eq:def}
\end{align}
In particular this does not assume an error smaller than $N^{-1}$.

For disjoint translates $B_j$ of a square of side $s$, subadditivity (including their complement) gives $\sum_j D(\sigma_{L,C,B_j}\Vert\tau_{B_j})\le D(\sigma_{L,C}\Vert\tau_C)$. Pack $M=\lfloor L/s\rfloor^2$ squares and average the bound over the $N$ translations of that packing. Each translated square occurs $M$ times. At least one translated square $B$ thus satisfies
\[
 D(\sigma_{L,C,B}\Vert\tau_B)\le (N/M) f_d(p).
\]
Choose $s=s_L\to\infty$ slowly enough that $s/L\to0$ and $s^2(f_d(p)+p)\to0$. On the chosen $B$ the probability of a nonblank spin is at most $s^2p$ by the union bound for the commuting $q_x$. Projecting gently onto the all-blank subspace and then replacing its conditional catalyst by the original catalyst marginal gives
\[
 T(\sigma_{L,SC,B},\blank_B\otimes\tau_B)
 \le 2\sqrt{s^2p}+\sqrt{D(\sigma_{L,C,B}\Vert\tau_B)/2}\longrightarrow0 .
\]
Here the last term is Pinsker's inequality. The first bound follows, for example, by comparing the state and its normalized blank projection, whose trace distance is at most the square root of the projection failure probability by purification; use contractivity on their catalyst marginals. Only the chosen square is guaranteed to be good (Figure~\ref{f:window}).

Translate its center to the origin using translations of blocked cells. The output reference $E_L\otimes\tau_C$ has the same limit after translation. On each bounded region there are finitely many possibilities for gate supports and a compact set of gates on those supports. A diagonal subsequence, with the uniform depth bound, gives a circuit $U_\infty$ on the plane whose forward and backward actions converge locally. Testing the definition of $\sigma_L$ against any local observable now gives
\begin{equation}\label{eq:trace}
 U_\infty(\blank\otimes\tau)U_\infty^\dagger=e\otimes\tau .
\end{equation}
Here $\tau$ denotes the product tracial state of the quasi-local catalyst algebra, not an infinite-dimensional density matrix. The next lemma applies to \eqref{eq:trace}. If $V$ is its induced catalyst automorphism (also denoting its state action), then $(\id\otimes V^{-1})U_\infty$ has the claimed properties.
\end{proof}

\begin{lemma}[Pure marginals and the trace]\label{l:pure}
Suppose a bounded-propagation automorphism $U$ with bounded-propagation inverse sends $a\otimes\tau$ to $b\otimes\tau$, where $a,b$ are pure states on the noncatalyst sheet. There is a reversible catalyst QCA $V$ such that $U(a\otimes\phi)=b\otimes V(\phi)$ for all catalyst states $\phi$.
\end{lemma}
\begin{proof}
First perturb the trace on finitely many sites $B$. Every such state $\nu_B\otimes\tau_{B^c}$ is dominated as a positive functional by $K\tau$ for finite $K$. Therefore its resulting system marginal is dominated by $Kb$ and equals $b$: for $K>1$ express $b$ as a convex combination of that marginal and the normalized difference, and use purity. A bipartite state with pure marginal factors over it. Indeed slicing by any effect on the other algebra gives a positive functional dominated by the pure state and hence proportional to it. This proves factorization by linearity on local products. For any full catalyst state $\phi$, perturbations with $\nu_B=\phi_B$ coincide with it on arbitrarily large finite regions. By locality each fixed output expectation stabilizes, giving the factorization for $\phi$ and a channel $\Phi$ on catalyst states.

Apply the same argument to the inverse and the pure state $a$, to obtain $\Psi$. The identities on the entire input and output product-state families imply $\Phi\Psi=\Psi\Phi=\id$. Their duals are mutually inverse unital completely positive maps. For such a map $F$ with inverse $G$, Schwarz for $F$ gives $F(A)^*F(A)\le F(A^*A)$; Schwarz for $G$ gives $A^*A\le G(F(A)^*F(A))$, forcing equality in both. Polarization makes $F$ multiplicative. Both dual actions are partial expectations of the conjugated local observable against $a$ or $b$. This gives strict propagation in both directions.
\end{proof}
To apply the result to a phase, choose a pure on-site product $b$. Conjugating the product-projector parent by the plane QCA gives a commuting-projector parent of $e\otimes b$: each term has norm one and lies in a $2R$-neighborhood of its original site, so the interaction has uniformly bounded range and local norm even without translation invariance. For example, pulling a local excitation back through the automorphism gives exactly its product-parent energy form and hence the unit bulk gap. Here the input from two-dimensional phase theory is that a commuting-projector phase cannot carry the nonzero thermal Hall response of a genuine E8 bulk \cite{ks}. In a bulk parent comparison, assume the target parent is uniformly local and its energy form has a spectral gap on the orthogonal complement of the common vacuum in the vacuum representation. The interpolating forms remain uniformly local and have at least the smaller gap. This invokes the bulk response comparison under its gapped-path hypotheses, not a spectral gap in every representation. One does not periodize the limiting inhomogeneous QCA or assume that finite-volume projectors converge in norm. The algebraic conclusion of the theorem, independent of this phase interpretation, is the plane QCA itself. When $\eta_L=0$ already at finite $L$, all $p_x$ vanish, so $\sigma_{L,S}$ is blank; \eqref{eq:def} then forces $\sigma_{L,C}=\tau_C$ and $S(E_L)=0$. The tracial conversion is then exact at that size.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/window.pdf}
\caption{The selected window in Theorem~\ref{t:rob}. \textbf{A.} The packing argument selects a translate on which the entropy deficit is small; it does not say where that translate lies. \textbf{B.} A separate four-cell ring with nonuniform partial-swap angles $(0.04,0.12,0.35,0.18)$ radians illustrates the local bound. For each neighboring pair, filled points show the trace distance of the inverse tracial-replacement state from blank times trace; open points show $2\sqrt{\sum_{x\in B}p_x}+\sqrt{D(\sigma_{C,B}\Vert\tau_B)/2}$. These finite distances are not measurements of chirality.}\label{f:window}
\end{figure}

\section{Repeated use and a target-side error floor}\label{s:target}
The rank condition can instead be placed on the \emph{target}. For a pure $\psi$ define $\mathcal G_\psi(r)=\bigcap_B(\supp\psi_B\otimes\cH_{B^c})$, the intersection over balls of radius $r$, and $g_\psi(r)=\dim\mathcal G_\psi(r)$. If a pure $c$ is returned jointly and exactly, the sequential use of $U$ with $n$ new blank sheets outputs $E^{\otimes n}\otimes c$. Conjugate the $nN$ independent blank-spin projectors through this circuit, and take $r$ containing their supports (for example $nR$). Each local output density support is a product of the corresponding supports of $E$ and $c$. Positivity implies the joint kernel contains $\mathcal G_E(r)^{\otimes n}\otimes\mathcal G_c(r)$, while conjugation shows its dimension is $\dim\cH_C$. Consequently
\[
 g_E(r)^n g_c(r)\le\dim\cH_C.
\]
For targets faithful on every fixed ball, $g_E=\dim\cH_S$. If $\log\dim\cH_C\le aN$ and $\log\dim\cH_S\ge bN>0$, a \emph{fixed} $n>a/b$ excludes preparation for all sufficiently large tori. This reasoning is dimension-independent. A nonzero-density faithful core suffices if the excluded target factors are product states kept fixed. The bound can be vacuous when $g_E(r)=1$.

\begin{proposition}[Explicit global bound]\label{p:floor}
Suppose each of $N$ system sites has dimension $d$, $\dim\cH_C\le e^{aN}$, and $E$ is a pure target. Write $\epsilon=T(U(\blank\otimes C)U^\dagger,E\otimes C)$ for the \emph{global} one-use joint error, with the same (possibly mixed) catalyst $C$ returned. Take a fixed $n$ with $n\log d>a$. On the system part of every evolved blank-constraint window of the repeated circuit assume $(E^{\otimes n})_{X_S}\ge\mu\,\one/\dim\cH_{X_S}$. For $0<t<(d-1)/d$ with $\delta=\log d-a/n-f_d(t)>0$,
\begin{equation}\label{eq:ef}
 \epsilon\ge\frac{\mu t}{n}(1-e^{-nN\delta}).
\end{equation}
\end{proposition}
\begin{proof}
Write $M=nN$ and $H_n$ for the sum of the evolved system constraints. Contractivity and the triangle inequality show inductively that the actual joint $n$-use state differs from $E^{\otimes n}\otimes C$ by at most $n\epsilon$, with correlations to previous outputs included. The actual state has zero energy. For $\sigma=\one/d^{M}\otimes C$, local domination on each constraint therefore gives $\Tr(\sigma H_n)\le M n\epsilon/\mu$.

No purity of $E$ is used in this estimate. The eigenvalues $j$ of $H_n$ have multiplicities $\dim\cH_C\binom{M}{j}(d-1)^j$. Exponential tilting of the binomial sum gives $\sum_{j\le tM}\binom{M}{j}(d-1)^j\le\exp(M f_d(t))$: minimize $e^{utM}(1+(d-1)e^{-u})^M$ over $u\ge0$. Since $\|\sigma\|_\infty\le d^{-M}$, the low-energy space has weight at most $\exp(-M\delta)$ in $\sigma$. The complement has energy greater than $tM$. Comparing its contribution to the upper bound proves \eqref{eq:ef}.
\end{proof}
For fixed $n$ and $t$, the bound is positive in the thermodynamic limit only if the local comparison uses a size-independent $\mu>0$. Finite-volume full rank by itself does not supply one. A one-copy normalized lower bound $m$ on radius-$nR$ target reductions supplies $\mu=m^n$ even when a particular window uses fewer copies. No comparable lower bound on the catalyst is needed. This explicit global estimate is complementary to Theorem~\ref{t:rob}, whose error is joint and local, whose target need not be faithful, and whose floor is nonconstructive. Neither statement says that all E8 representatives are locally faithful.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/floor.pdf}
\caption{Finite-size repeated-use control for $d=2$, $\dim\cH_C=2^N$, $n=2$, $t=0.08$. \textbf{A.} Filling the lowest constraint-energy levels up to the eigenvalue cap $2^{-2N}$ gives the exact minimum energy density over the capped states (filled points). Open points give the weaker bound $t(1-e^{-2N\delta})$. \textbf{B.} Dividing that bound by $n$ gives the certified lower bound on $\epsilon/\mu$ in \eqref{eq:ef}. This is not a computed preparation error or an estimate of $\mu$. Lines join the displayed system sizes.}\label{f:floor}
\end{figure}

\section{Gapped sectors of a constrained spectator}\label{s:sector}
The support of a constrained state is generally not a tensor product of local Hilbert spaces. A reversible rule on that support is not necessarily a physical QCA. We now separate a faithful factor $F$ from a genuinely constrained factor $G$ and identify just the physical QCA on $F$ that is needed.

\begin{theorem}[Exact sector cancellation]\label{t:sec}
Let a pure returned catalyst be $f\otimes g$ on $F,G$, with $f$ faithful on the required bounded regions. Take $E$ to be the unique torus ground vector of its specified uniformly gapped local target parent. This last hypothesis enters the phase comparison, not the algebraic decomposition. Let $K=\bigoplus_{a=1}^m K_a$, with projectors $P,P_a$, be the common kernel of bounded local positive terms of a uniformly gapped frustration-free Hamiltonian on $G$, where $m$ is fixed. On the supports of single-site $F$ matrices, the local constraints, the local observables generating the center below, and their $R$-neighborhoods in either conjugation, assume every supported $G$-operator obeys
\begin{equation}\label{eq:block}
 P O P=\bigoplus_a\omega_a(O)\one_{K_a}.
\end{equation}
Suppose the compressed local observables generate the central projections $P_a$, and $g\in K$ has a nonzero component in each $K_a$. Each $K_a$ is in addition the ground space of a uniformly gapped local sector Hamiltonian with additive phase charge $c_a$, defined on the gapped stacks in question and invariant under stable circuit equivalence and uniformly gapped local paths. If a bounded-depth two-dimensional bosonic circuit prepares a pure uniformly gapped target $E$ from a blank and returns $f\otimes g$ exactly, there is a permutation $\pi$ such that
\[
 c_a=c_E+c_{\pi(a)} .
\]
In particular each cycle length $\ell$ satisfies $\ell c_E=0$. Real-valued chiral charge must vanish.
\end{theorem}
\begin{proof}
By \eqref{eq:block}, all normalized vectors in $K_a$ have the same reduction on each specified window. Off-diagonal sector matrix elements of any local observable vanish. Hence $g$ has local density equal to a mixture of the sector reductions with strictly positive weights, and its support contains the support of every vector of $K$ there. Conjugate the original $G$ constraints and blank $S$ projectors by $U$. Their joint kernel is the image of $\ket{\blank}\otimes\cH_F\otimes K$. Each conjugated term kills $\ket e\otimes\cH_F\otimes K$ by positivity, the just-established local support inclusion and faithfulness on $F$. The two subspaces have equal dimensions. Restriction therefore induces a unitary $V_K$ of $\cH_F\otimes K$.

On this space consider the algebra
\[
 \cA=\bigoplus_a\bigl(\mathcal B(\cH_F)\otimes\one_{K_a}\bigr).
\]
It is generated by compressed local operators: products of physical single-site $F$ matrices generate the entire first factor, and the assumed central generators isolate each sector. Compressing a conjugated local $F/G$ observable by $U$ in the output system state and by $P$, or by $U^\dagger$ in the input system state and by $P$, gives its two induced conjugations on the code, just as in Theorem~\ref{t:exact}. Each underlying physical operator is still local before the $P$ sandwich. Decompose it into $F$ and $G$ matrix elements on its light cone. Equation~\eqref{eq:block} places the compression in $\cA$ in both directions. Thus $V_K$ normalizes $\cA$. This step does not require physical $G$ observables to preserve $K$.

The normalizer permutes the minimal central projections, giving $\pi$. On a single block the resulting automorphism of the $F$ matrix algebra is inner. After conjugating by a unitary $V_{F,a}$ implementing it, the remaining map commutes with all $F$ matrix units and is consequently $\one_F\otimes L_a$ for a unitary $L_a:K_a\to K_{\pi(a)}$. More explicitly, the diagonal matrix units force a block diagonal action in an $F$ basis, and the off-diagonal units identify all diagonal blocks. In particular $\dim K_a=\dim K_{\pi(a)}$: the local algebra does not say that logical vectors are unchanged. For any local $F$ operator the forward and reverse conjugations on a fixed branch are the $F$ part of the compressed physical observable evaluated in the corresponding sector. The $G$ evaluation only replaces matrix coefficients by scalars and hence does not enlarge $F$ support. Both $V_{F,a}$ and its inverse propagate within the original light cone.

For a fixed branch $a$ compose $U$ with the inverse physical $F$ QCA on that branch, defined on \emph{all} physical $F$ states, not a conditional gate controlled by an unobservable global sector. For a product $b$ on $F$ this sends $\ket{\blank}\otimes\ket b\otimes K_a$ onto $\ket e\otimes\ket b\otimes K_{\pi(a)}$. The finite-system decomposition and paired-shift construction following Theorem~\ref{t:exact} apply to this physical torus QCA. The resulting stable circuit preserves the input charge; no plane-to-torus inference is required. The QCA-conjugated input parent and the specified output parent have the same ground projector, so the gapped interpolation following Theorem~\ref{t:exact} applies. The sector-parent gaps enter this comparison; no estimate on the gap of the parent of the unsplit $K$ was used in the algebraic argument. Additivity now yields the displayed equation. Summing around one cycle gives the result. If sector permutations depend on system size one can take a subsequence of constant permutation as $m$ is fixed.
\end{proof}
For $m=1$ the compression is scalar (local indistinguishability), and the induced unitary on the constrained space is $V_F\otimes L$ without sector dependence. A toric-code layer is an example on windows smaller than its code distance. In contrast, in the repetition code $K=\operatorname{span}\{\ket{0\cdots0},\ket{1\cdots1}\}$ a single-site $Z$ distinguishes the two summands, and the two-sector cat occupies both. The local ferromagnetic checks $(\one-Z_iZ_j)/2$ give the common kernel on the connected torus. The sector representatives are product states with gapped parents. Thus a faithful critical sheet with this repetition layer still cannot prepare E8, even though one-sector scalar compression fails. No chiral charge has been assigned to the cat or to $f$. The cycle relation does not eliminate finite-order charges in general. No robustness with respect to approximate sector indistinguishability is asserted here.

\section{Entropy capacity of a stabilizer spectator}\label{s:stabilizer}
The robust obstruction admits a different treatment of constraints. Take the input catalyst as well as its ideal return to be $f_L\otimes g_L$, where $f_L$ is uniformly locally faithful and $g_L$ is a pure ground state of a fixed-period commuting Pauli stabilizer Hamiltonian on $O(N)$ qubits with $O(N)$ bounded local checks. Assume $\log k_L=o(N)$ for the common $+1$ eigenspace dimension $k_L$. Require a unique pure frustration-free vacuum $g$ on the plane and local convergence to it; this is not a claim of uniqueness among charged algebraic ground states. Suppose $E_L$ has pure limit $e$, as in Theorem~\ref{t:rob}. All reference families have fixed common period. Enlarge the fixed joint error windows to include the evolved support of each original local check as well as each blank projector.

\begin{proposition}
Vanishing uniform joint error under these assumptions gives a physical QCA taking $\blank\otimes b\otimes g$ to $e\otimes b\otimes g$ for every product $b$ on $F$. When $g$ represents a gapped phase with an additive QCA-invariant chiral charge and $e$ is a gapped pure bulk, this excludes nonzero $c_e$. In particular one may take the ordinary toric-code spectator and the E8 target.
\end{proposition}
\begin{proof}
Let $\sigma=U_L^\dagger(E_L\otimes\tau_F\otimes g_L)U_L$. Uniform faithfulness on $F$ alone compares each conjugated positive constraint to the true output, because the factors $E_L$ and $g_L$ are unchanged in this comparison. The true input is blank on the system and lies in the common $+1$ check space on $G$, so the corresponding conjugated violations vanish in the true output. Each blank or original check violation in $\sigma$ is therefore at most $p=\eta_L/\mu$. Choose a maximal independent subset of $r$ original bounded checks generating the full stabilizer check group. For any state $\zeta$ on $G$, dephasing in their syndrome subspaces cannot decrease entropy. All syndrome blocks have dimension $k_L$: in $\prod_j(\one\pm s_j)/2$, only the identity term has nonzero trace by independence. Conditional block entropy is therefore at most $\log k_L$. Shannon subadditivity for the syndrome bits gives
\[
 S(\zeta)\le\sum_{j=1}^r h_2(\Pr\nolimits_\zeta[s_j=-1])+\log k_L .
\]
Combining this with the one-cell system bound and $S(\sigma)\ge N\log d_F$ yields, for small $p$,
\[
 D(\sigma_F\Vert\tau_F)\le N f_d(p)+r h_2(p)+\log k_L=o(N).
\]
The same packing argument now extracts centers of slowly growing blocks on which $\sigma_F$ tends to the trace on every fixed patch. Pass to a convergent subsequence of circuits and translated reference states. The limiting system is blank on every site. All local $G$-check expectations are $+1$ from the uniform violation estimates, so the limiting $G$ marginal is $g$ by the vacuum hypothesis. The pure blank and pure $g$ factorize from $F$, giving the exact tracial identity with pure non-$F$ input $\blank\otimes g$ and output $e\otimes g$. Lemma~\ref{l:pure} removes $F$. Stable QCA phase equivalence now gives $c_g=c_e+c_g$; the trace factor and the gapless state have disappeared before this equality is used.
\end{proof}
The toric code has $k_L=4$ on a torus and a unique frustration-free vacuum on the infinite plane \cite{naaijkens}. The latter is not uniqueness among all infinite-volume ground states, which include charged sectors \cite{cha}. The repetition code instead has distinct frustration-free plane vacua and is covered by the previous exact theorem, not this argument. More generally, one may replace the stabilizers by a uniformly gapped frustration-free spectator with the same pure-vacuum and phase hypotheses if, uniformly for states of energy at most $pN$, it is \emph{known separately} that $S(\zeta)\le N a(p)+o(N)$ with $a(p)\to0$. For bounded positive local terms of bounded density, the comparison gives energy $O(pN)$; this substitutes directly in the entropy inequality. A gap alone is not a proof of such an entropy bound.

\section{A separate Gaussian obstruction}\label{s:gauss}
The bosonic E8 state is not a band projector. The following complementary question about Gaussian dynamics can be answered without local faithfulness. Let $P_0$ be a constant system occupation projector, $Q(k)$ the system output, $X(k)$ the returned catalyst covariance. A translation-invariant number-conserving one-particle circuit has symbol $U(k)$, unitary on the two-dimensional Brillouin torus. Initially there are no system--catalyst cross blocks. We use the diagonal covariance equations below and do not need to assume extra regularity of $X$.

\begin{theorem}\label{t:gauss}
If $U$ has fixed finite one-particle range and finite unit cell, and $Q(k)$ is a real-analytic projector, exact return of $X(k)$ implies $c_1(\operatorname{im}Q)=0$. Neither purity nor smoothness of $X$ is required.
\end{theorem}
\begin{proof}
Write $U=\left(\begin{smallmatrix}A&B\\F&D\end{smallmatrix}\right)$. At each real momentum one has
\[
 X=FP_0F^\dagger+DXD^\dagger,\qquad Q=AP_0A^\dagger+BXB^\dagger .
\]
First show that all fixed points of the first equation give the same second term in $Q$. The contraction $D$ splits into its reducing unitary part and a complementary stable part. Indeed a peripheral eigenvector saturates $\|Dv\|\le\|v\|$, so $D^\dagger Dv=v$ and its eigenspace reduces $D$. The powers of $D$ are bounded, excluding a peripheral Jordan block. On the remaining part $D^n\to0$. Since $B^\dagger B=\one-D^\dagger D$, $B$ vanishes on the unitary part. The difference $\Delta$ of any two, even complex matrix, fixed points satisfies $\Delta=D^n\Delta(D^\dagger)^n$. This forces every stable or mixed block of $\Delta$ to vanish, so $B\Delta B^\dagger=0$.

Finite propagation means that all coefficients are in the Laurent ring $\mathcal R=\mathbb C[z_1^{\pm1},z_2^{\pm1}]$, with $z_j=e^{ik_j}$. In matrix expressions the adjoint uses coefficient conjugation, inversion of monomials, and transposition. Vectorize the equation for $X$ as $(\one-D^\#\otimes D)x=f$, with $\#$ denoting entrywise coefficient conjugation and monomial inversion, without transposition. Let the coefficient matrix have generic rank $r$. Every augmented minor of size $r+1$ vanishes on the real torus by existence of a solution, hence is identically zero (uniqueness of Laurent Fourier coefficients). The system is consistent over the fraction field of $\mathcal R$. Solve using a nonzero $r$-minor to obtain a rational particular solution $x_*$. On its open set of definition the uniqueness just proved gives the same $Q$ as the physical solution, even if the latter is discontinuous. The rank may fall on a whole curve; no regularity of the unitary part is needed.

Each entry $q$ of $Q$ therefore agrees on a dense open set with a reduced Laurent fraction $p/d$. We show that $d$ has no zero on the real torus. If an irreducible factor $f$ of $d$ vanished at a real-torus point, the real-analytic $q$ would extend holomorphically near that point in complexified torus coordinates. The identity $p=dq$ extends there by uniqueness on a totally real open set. Hence $p$ vanishes on a local complex neighborhood within $f=0$. An open analytic piece of that irreducible hypersurface contains smooth points and is Zariski dense, so $f$ divides $p$, contrary to reduction. This is where analyticity, not mere boundedness, is used. Take a common nowhere-vanishing denominator and write $Q=N/d$.

For $d^\#$ the Laurent conjugate define
\[
 H_{\rm flat}=d^\#d(\one-Q)=d^\#d\,\one-d^\#N.
\]
This Laurent Hermitian Hamiltonian has exactly flat occupied kernel $\operatorname{im}Q$ and complementary eigenvalue $|d|^2$ bounded away from zero on the compact torus. The no-go theorem for an isolated group of exactly flat bands of a strictly finite-range Hamiltonian \cite{chen} gives the asserted zero total Chern number (the zero and identity projectors are immediate). Polynomial-bundle obstructions of related type occur in \cite{dubail}.
\end{proof}
At finite size a compatible version requires a fixed analytic $Q$ sampled on the finite momentum grids, and uniformly bounded degree and matrix dimension of $U_L$. Fourier inversion bounds the finitely many Laurent coefficients of $U_L$ by its unitary grid values once the grid exceeds the degree bandwidth. Extract a convergent subsequence; density of the grids gives a Laurent unitary in the limit. At each $k$ extract a further subsequence of diagonal catalyst covariances on grid points approaching $k$, using $0\le X_L\le\one$. The linear equations then have a solution at that $k$; no globally continuous choice is needed. The catalyst may be inhomogeneous or non-Gaussian: each diagonal momentum block of its two-point function evolves independently in a translation-invariant Gaussian circuit. Such catalysts do not evade the conclusion under these hypotheses; the proof does not infer the full many-body state from its covariance. This conclusion is not justified by one finite momentum grid.

\paragraph{Smooth but not necessarily finite-range unitaries.}
A related argument works under a different assumption. Suppose that $X=P_C$ is a projector smooth off finitely many points, that $Q$ is smooth and that the exact \emph{block-diagonal} identity $Q\oplus P_C=U(P_0\oplus P_C)U^\dagger$ holds there, for a globally smooth periodic $U$. Put $\mathcal F(P)=\Tr(P\,dP\wedge dP)$. Changing a local occupied frame by $U$ changes the trace Berry connection by the globally single-valued one-form, smooth off the punctures, $\alpha=\Tr((P_0\oplus P_C)U^\dagger dU)$. Thus $\mathcal F(Q)-\mathcal F(P_0)=d\alpha$ off the punctures: the catalyst curvature cancels before integration. The coefficients of $\alpha$ are bounded by the matrix dimension times the derivative bound on $U$. Boundary integrals on shrinking circles tend to zero, and the omitted area contributes vanishing smooth target curvature. Stokes then gives $(2\pi i)^{-1}\int\mathcal F(Q)=0$. The same proof permits singular sets admitting neighborhoods with vanishing area and total boundary length. It does not cover a general Fermi surface; Theorem~\ref{t:gauss} covers that case under strictly finite range. The matrix arguments also apply to the total occupied Bogoliubov--de Gennes projector with its physical particle--hole redundancy, not to every possible symmetry-protected invariant.

\paragraph{What is imported.}
The last step of Theorem~\ref{t:gauss} is exactly a flat-band obstruction, not a classification proved here. Goldstein's finite-range dissipative preparation obstruction also reduces to a flat-band theorem \cite{goldstein}. Exact return in our finite-dimensional covariance equation need not involve a unique steady state or a uniform mixing rate. The proof instead uses the fact that the emitted covariance is insensitive to the choice of fixed point on the preserved subspace.

\section{Controls and limits}
We illustrate the distinction between algebraic conclusions and finite checks with three controls. First, on eight spins in each of two registers, two layers of swaps implement opposite shifts. In the system register start with a product of singlets on blocked sites, and in the other register take a translation eigenstate of the periodic antiferromagnetic Heisenberg chain. The shifted dimer pattern is prepared and the catalyst returns with unit fidelity to numerical precision. This is an allowed shift mechanism, not preparation of an intrinsically chiral output. If a catalyst reduction is rank deficient, it is easy to construct a positive projector that kills the true state but has expectation one on another catalyst vector. Full local rank is doing work in the finite theorem.

Second, a four-cell partial-swap calculation with eight qubits and nonuniform mixing angles gave an entropy deficit $0.0075461$ against the upper bound $0.8944943$ in \eqref{eq:def}. For independent syndrome noise in the eight-edge, $2\times2$ toric code there are six independent checks and four logical ground states. Choosing the syndrome distribution as independent biased bits and mixing uniformly within each block saturates the syndrome entropy bound. In the five-qubit distance-three code, all 106 Pauli words of weight at most two compress to scalars; a local $Z$ in the repetition code does not. The latter is a negative control for scalar compression, not a counterexample to finite-sector cancellation.

Third, the exact low-energy multiplicity sum in Proposition~\ref{p:floor} with $d=2$, $\dim\cH_C=2^N$, $n=2$, $t=0.08$ gives a minimal mean energy density of $0.1127102$ at $N=256$ for unit-trace states with maximal eigenvalue at most $2^{-512}$. The proof only needs the weaker lower bound $0.08(1-e^{-512\delta})$ (Figure~\ref{f:floor}). The band-projector numerical check is likewise limited: a rational analytic projector on a $41\times41$ mesh gives vanishing Chern sum within roundoff, whereas a nontrivial Chern-insulator reference on a $61\times61$ mesh has Chern number $-1$ in the chosen orientation. Neither calculation simulates an E8 state.

The hypotheses delimit which errors are excluded. A single controlled flip with a catalyst of populations $(1-\lambda,\lambda)$ can have ideal joint error $\lambda$ and tracial-replacement excitation $1/2$ as $\lambda\downarrow0$. Finite-volume nonsingularity does not guarantee the uniform $\mu$ of Theorem~\ref{t:rob}. A sequence of finite-volume pure cat states can have a mixed plane limit. The pure-marginal lemma would then fail: on the half-line, swapping two sheets cell by cell and then swapping adjacent opposite-sheet factors produces a fresh mixed endpoint from a tracial catalyst in an otherwise blank output, with a one-sided, noninvertible induced catalyst shift. Nor does a small entropy-deficit density make every window tracial, which is why the homogeneity of the reference bulk matters.

There is one more necessary condition for an exact proposal based on a bounded-bond-dimension projected entangled-pair state. Absorbing a uniformly local circuit into such tensors enlarges the bond bound by a constant independent of $L$. If the resulting state factorizes as $E\otimes c$, choose a product basis bra with nonzero amplitude in $c$ and contract its physical legs. This exhibits a bounded-bond representation of $E$ up to a nonzero scalar. It is not postselection in the preparation protocol, nor does it give a fixed translation-invariant tensor or a generally gapped parent. The free-fermion obstruction does not thereby prove a no-go for all interacting tensor networks.

The open case is a critical state with intrinsic local constraints not reducible to faithful matter, gapped sectors with the stated local algebra, or a spectator with the stated entropy capacity and pure vacuum. Nothing here constructs such a catalyst or proves that one exists. Conversely, exact finite-range and fixed-dimension assumptions cannot be removed by identifying two long-distance field theories or by observing a chiral-looking entanglement spectrum.
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small
\bibitem{lan} T.~Lan, L.~Kong and X.-G.~Wen, Theory of $(2+1)$-dimensional fermionic topological \mbox{orders} and fermionic/bosonic topological \mbox{orders} with symmetries, \emph{Phys. Rev. B} \textbf{94}, 155113 (2016). \href{https://doi.org/10.1103/PhysRevB.94.155113}{doi:10.1103/PhysRevB.94.155113}.
\bibitem{stephen} D.~T.~Stephen, R.~Nandkishore and J.-H.~Zhang, Many-body quantum catalysts for transforming between phases of matter, \emph{PRX Quantum} \textbf{6}, 020353 (2025). \href{https://doi.org/10.1103/PRXQuantum.6.020353}{doi:10.1103/PRXQuantum.6.020353}.
\bibitem{fh} M.~Freedman and M.~B.~Hastings, Classification of quantum cellular automata, \emph{Commun. Math. Phys.} \textbf{376}, 1171--1222 (2020). \href{https://arxiv.org/abs/1902.10285}{arXiv:1902.10285}.
\bibitem{haah} J.~Haah, Clifford quantum cellular automata: trivial group in 2D and Witt group in 3D, \emph{J. Math. Phys.} \textbf{62}, 092202 (2021), Appendix A, Theorem A.1. \href{https://arxiv.org/abs/1907.02075}{arXiv:1907.02075}.
\bibitem{ks} A.~Kapustin and L.~Spodyneiko, Thermal Hall conductance and a relative topological invariant of gapped two-dimensional systems, \emph{Phys. Rev. B} \textbf{101}, 045137 (2020). \href{https://arxiv.org/abs/1905.06488}{arXiv:1905.06488}.
\bibitem{peschel} I.~Peschel, Calculation of reduced density matrices from correlation functions, \emph{J. Phys. A} \textbf{36}, L205--L208 (2003). \href{https://arxiv.org/abs/cond-mat/0212631}{arXiv:cond-mat/0212631}.
\bibitem{naaijkens} P.~Naaijkens, Localized endomorphisms in Kitaev's toric code on the plane, \emph{Rev. Math. Phys.} \textbf{23}, 347--373 (2011). \href{https://arxiv.org/abs/1012.3857}{arXiv:1012.3857}.
\bibitem{cha} M.~Cha, P.~Naaijkens and B.~Nachtergaele, The complete set of infinite volume ground states for Kitaev's abelian quantum double models, \emph{Commun. Math. Phys.} \textbf{357}, 125--157 (2018). \href{https://arxiv.org/abs/1608.04449}{arXiv:1608.04449}.
\bibitem{chen} L.~Chen, T.~Mazaheri, A.~Seidel and X.~Tang, The impossibility of exactly flat non-trivial Chern bands in strictly local periodic tight binding models, \emph{J. Phys. A} \textbf{47}, 152001 (2014). \href{https://arxiv.org/abs/1311.4956}{arXiv:1311.4956}.
\bibitem{dubail} J.~Dubail and N.~Read, Tensor network trial states for chiral topological phases in two dimensions and a no-go theorem in any dimension, \emph{Phys. Rev. B} \textbf{92}, 205307 (2015). \href{https://arxiv.org/abs/1307.7726}{arXiv:1307.7726}.
\bibitem{goldstein} M.~Goldstein, Dissipation-induced topological insulators: a no-go theorem and a recipe, \emph{SciPost Phys.} \textbf{7}, 067 (2019). \href{https://arxiv.org/abs/1810.12050}{\mbox{arXiv:1810.12050}}.
\bibitem{fan} R.~Fan, Y.~Wu, Y.~Bao and Z.~Dai, No-go theorems for sequential preparation of two-dimensional chiral states via channel-state correspondence (2025 preprint). \href{https://arxiv.org/abs/2511.19612}{arXiv:2511.19612}.
\bibitem{gass} J.~Gass and M.~Levin, Many-body systems with spurious modular commutators, \emph{Phys. Rev. Lett.} \textbf{133}, 256604 (2024). \href{https://arxiv.org/abs/2405.15892}{arXiv:2405.15892}.
\end{thebibliography}
\end{document}